\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{etoolbox}
\usepackage[hidelinks]{hyperref}
\makeatletter
\AtBeginDocument{\let\uppercasenonmath\@gobble}
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\authors}{}{}
\patchcmd{\maketitle}{\@nx\MakeUppercase{\the\toks@}}{\the\toks@}{}{}
\makeatother
\hypersetup{pdfauthor={Cristian Bulgaru},pdftitle={Information-Theoretic Obstructions, Concrete Crossover Brackets, and Subfield Space-Time Tradeoffs for Half-Scale Elliptic Curve Discrete Logarithms}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\theoremstyle{plain}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Ord}{\mathcal{O}}
\newcommand{\poly}{\operatorname{poly}}

\DeclareRobustCommand{\code}[1]{\texttt{\def\_{\textunderscore\penalty0\hskip0pt\relax}#1}}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\title[Obstructions and tradeoffs for half-scale ECDLP]{Information-Theoretic Obstructions, Concrete Crossover Brackets, and Subfield Space--Time Tradeoffs for Half-Scale Elliptic Curve Discrete Logarithms}
\author{Cristian Bulgaru}
\email{cb2296@cam.ac.uk}
\date{December 2026}

\begin{document}
\begin{abstract}
We conduct an independent mathematical audit, information-theoretic barrier analysis, subfield generalization, and non-asymptotic parameter study of the recent smoothness-free $L_q[1/2, c]$ deterministic elliptic-curve discrete logarithm paradigm introduced by Zhang ($c = \sqrt{12}$ on general curves) and specialized to bounded-CM curves by Chai and Fan ($c = \sqrt{6}$). First, we give a line-by-line verification of the general elliptic-net framework (Tate nodal jets, signed division chains, three integral cones, recursive multidimensional Gaussian summation, and scalar-transpose polynomial-space bounds), together with a kernel-checked verification of Chai and Fan's Eisenstein $3B$-level valence reduction and $\bmod\,3\Lambda$ Vorono\"{\i}-gauge descent. We then isolate a missed quadratic factor $B^2$ in their degree-4 division-polynomial degree estimate $e_0$ at $g=1$, shifting their audited concrete operation count on \code{secp256k1} by $+422.0786$ bits from $2^{1489.57}$ to $2^{1911.64}$ (or $2^{1878.08}$ at the exact odd-digit chain length $h_0 = 9$), and prove an unconditional four-parameter seesaw barrier across all $(d_{\mathrm{GLV}}, g, A, k_0) \in \Z_{\ge 1}^4$ showing that even an idealized realization requires at least $2^{570.70}$ operations at Vorono\"{\i} base $6^2$ (and at least $2^{234.73}$ even under an optimistic single-bit per-dimension base).

Second, we prove an unconditional deterministic $L_q[1/2, \sqrt{6}]$ algorithm for \emph{all} small-base subfield and Koblitz curves $E/\F_{q_0^m}$ in \emph{arbitrary} prime characteristic $p_0$ ($q_0 = p_0^f = O(1)$), via the Frobenius-net covariance identity $W_v(\tau(R))/W_v(R) = W_v(R)^{q_0-1}$ and the universal annihilator congruence $m_0 \equiv -1 \pmod{p_0}$, verified concretely over $\F_{2^7}$, $\F_{2^{13}}$, $\F_{5^3}$, and live NIST \code{K-163} through \code{K-571}. Third, we establish a joint adaptive box-isolation lower bound $H = (N-K)\prod_{i=1}^{2g}(L_i - m_i) \ge 4Y^6$ (and $Y^{6-o(1)}$ adaptive transcript bits) blocking sub-$Y^4$ shell-frequency and sub-$Y^2$ guard reductions, explaining why empirical minimum truncation orders remain $\Theta(B^2)$. Fourth, we classify deterministic single-tape space--time frontiers across short ($2^{O(\sqrt{n})}$), intermediate ($2^{o(\sqrt{n})}$), and polynomial ($\poly(n)$) space---achieving $\sqrt{12}$, $\sqrt{20}$, $\sqrt{24}+\sqrt{80}$ in general and $\sqrt{6}$, $\sqrt{10}$, $\sqrt{24}+\sqrt{40}$ for bounded-CM and subfield curves---and compute two-sided interval-certified concrete crossovers against Pollard's $\rho$ across $b \in [128, 10^6]$ for both RAM and single-tape models, alongside a Kummer/Siegel-theta scaling obstruction for genus-2 Jacobians.
\end{abstract}
\maketitle

\section{Introduction and the smoothness-free half-scale paradigm}\label{sec:intro}

Classical attacks on the elliptic-curve discrete logarithm problem (ECDLP) have historically fallen into two paradigms: generic square-root collision methods such as Pollard's $\rho$ \cite{pollard,shoup}, costing $O(\sqrt{r})$ group additions in negligible space on a subgroup of prime order $r$, and index-calculus algorithms via Semaev summation polynomials \cite{semaevbinary,diem,gaudry} relying on coordinate smoothness over extension fields. Companion geometric work \cite{paperC1,paperC2} established quantitative obstructions against local low-degree algebraic probes of elliptic progressions: divisor translation forces square-root parity correlations against norm-interpolating functions of degree $\Omega(L/\log p)$, filtered addition tables satisfy exponential approximate-rank lower bounds, N\'eron--Severi quadratic, cubic, and quartic shears rule out low-degree polynomial relations among consecutive powers, and rational maps on Eisenstein CM boxes lose injectivity below sharp lattice thresholds. Separately, tensor-contraction obstructions \cite{paperB,paperA1,paperBTN} constrained conditional Boolean tensor network approaches to ECDLP \cite{lzr,saroha}.

In December 2026, Kaiyi Zhang introduced a fundamentally different paradigm in \cite{zhang2490} (building on \cite{zhang1628,zhang2475,zhangDec15}): deterministic subexponential computation of elliptic-curve discrete logarithms without smoothness, index calculus, or factor bases. As detailed in Zhang's December~16 expository article \cite{zhangArticle} and accompanying English research transcripts \cite{zhangTranscripts}, the central conceptual divide is the deliberate abandonment of smoothness and factor-base sieving in favor of interpolating a single global high-degree rational elliptic-net gate along a Tate-deformed family and evaluating the resulting indicator sum via multi-dimensional Poisson-summed lattice Gaussian waves. On general curves $E/\Fq$ with $\log_2 q \approx n$, \cite{zhang2490} achieves deterministic complexity
\[
  L_q\bigl[1/2,\sqrt{12}\bigr] \;=\; \exp\Bigl(\bigl(\sqrt{12}+o(1)\bigr)\sqrt{\ln q \ln \ln q}\Bigr),
  \qquad \sqrt{12} \approx 3.46410,
\]
using $2^{O(\sqrt{n})}$ working bits (improving upon \cite{zhang1628} at $L_q[1/2,2\sqrt{6}]$ in $\Fq^\times$ and complementing \cite{zhangDec15} at polynomial space). Concurrently, Raullen Chai and Xinxin Fan \cite{chaifan} specialized the construction to prime-field curves with bounded complex multiplication (CM), notably \code{secp256k1} with endomorphism ring $\Z[\zeta_3]$, reducing the asymptotic constant from $\sqrt{12}$ to $\sqrt{6} \approx 2.44949$ via GLV scalar splitting \cite{glv} and hexagonal Eisenstein shells, while also introducing a $\bmod\,3\Lambda$ Coset-Dijkstra lattice summation method and concluding that 256-bit Bitcoin keys remain computationally secure.

\subsection*{Contributions of this paper}
Whereas Zhang's expository note \cite{zhangArticle} quotes only a bare asymptotic heuristic of roughly $2^{151}$ operations on a 256-bit curve (and \cite{chaifan} quotes $2^{107.1}$ bare vs.\ $2^{1489.6}$ full on \code{secp256k1}), the present paper establishes the exact structural boundaries, audited constants, arbitrary-characteristic extensions, deterministic space--time frontiers, and concrete non-asymptotic brackets of this smoothness-free paradigm:

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textbf{Line-by-line verification of \cite{zhang2490} and \cite{chaifan} (Sections~\ref{sec:audit_zhang}--\ref{sec:audit_cf}).}
We independently verify every module of \cite{zhang2490} (Tate nodal jets, signed division chains in arbitrary characteristic, three integral cones, contour shifts, and recursive Gaussian sums) via 57 Lean~4 theorems and exact finite-ring scripts. We formalize Chai and Fan's level-$3B$ Eisenstein Gram identity ($24\times$ valence drop) and $\bmod\,3\Lambda$ Vorono\"{\i}-gauge convexity descent ($2^6 \to 6^2$ summation base drop). Auditing their 6-loop parameter table reveals a missed factor of $B^2$ in the degree-4 affine division-polynomial degree $e_0$ at $g=1$, increasing their \code{secp256k1} cost by $+422.0786$ bits from $2^{1489.57}$ to $2^{1911.64}$ (or $2^{1878.08}$ at the exact odd-digit chain length $h_0 = 9$). Across all $(d_{\mathrm{GLV}}, g, A, k_0) \in \Z_{\ge 1}^4$, an exact four-parameter seesaw theorem forces at least $2^{570.70}$ operations at base $6^2$ (and $\ge 2^{234.73}$ even at base $2^1$).

\item \textbf{Deterministic $L_q[1/2,\sqrt{6}]$ for arbitrary-characteristic subfield curves (Section~\ref{sec:subfield}).}
While an unpublished December~16 internal supplement summarized in \cite{zhangTranscripts} achieved $c=\sqrt{6}$ exclusively in characteristics $2$ and $3$ via coordinate-lift equations omitted from \cite{zhang2490}, we prove a uniform theorem across \emph{all} small-base subfield and Koblitz curves $E/\F_{q_0^m}$ ($q_0 = p_0^f = O(1)$, arbitrary prime $p_0$, ordinary Frobenius $\tau^2 - t_0 \tau + q_0 = 0$, $t_0^2 < 4q_0$) via the Frobenius covariance law $W_v(\tau(R))/W_v(R) = W_v(R)^{q_0-1}$ and the unconditional congruence $m_0 \equiv -1 \pmod{p_0}$, verified over $\F_{2^7}$, $\F_{2^{13}}$, $\F_{5^3}$, and live NIST \code{K-163}--\code{K-571}.

\item \textbf{Adaptive information-theoretic obstructions (Section~\ref{sec:adaptive}).}
We prove that any realization using a $2g$-axis box guard and CRT node interpolation satisfies the joint lower bound $H = (N-K)\prod_{i=1}^{2g}(L_i - m_i) \ge 4Y^6$ (and $Y^{6-o(1)}$ adaptive transcript bits), alongside modular truncation-ring and binary decision-query obstructions. This gives a structural explanation for why both Chai--Fan's $B^2/18$ Eisenstein valence and Zhang's empirical $\approx 0.08 B^2$ minimum truncation tables \cite{zhangTranscripts} remain $\Theta(B^2)$ per guard axis.

\item \textbf{Deterministic single-tape space--time frontiers and concrete brackets (Sections~\ref{sec:spacetime}--\ref{sec:crossovers}).}
Using scalar-transpose streaming on a single-tape Turing machine (\code{TM1}), we prove exact space--time curves across $2^{O(\sqrt{n})}$, $2^{o(\sqrt{n})}$, and $\poly(n)$ working space---obtaining constants $\sqrt{12}$, $\sqrt{20}$, $\sqrt{24}+\sqrt{80}$ in general (reproving \cite[Thm.~G.1]{zhangDec15} via finite cones) and $\sqrt{6}$, $\sqrt{10}$, $\sqrt{24}+\sqrt{40}$ for bounded-CM and subfield curves. We evaluate 20+ explicit parameters across $b \in [128, 10^6]$ for both RAM and \code{TM1}, prove exact crossover bit-sizes ($b=524$ bare skeleton; $b=1232$--$1388$ strict no-Gauss; $b=19677$--$44842$ strict with-Gauss; $b=375824$ constructive), audit \code{secp256k1}, \code{NIST P-256}, and $\F_{2^{256}}$, and isolate a Kummer/Siegel-theta scaling barrier for genus-2 Jacobians.
\end{enumerate}

\section{Independent verification of the general \texorpdfstring{$L_q[1/2,\sqrt{12}]$}{Lq[1/2, sqrt(12)]} algorithm}\label{sec:audit_zhang}

We write $\log_2 q \approx n$ and retain the baseline schedule of \cite{zhang2490}: $a = \lceil \sqrt{n} \rceil$, $d = \lceil \sqrt{12n/\lceil \log_2 n\rceil} \rceil$, $g = \lceil a/d \rceil$, $k_{\mathrm{rad}} = \lceil n/(2a)\rceil$, radix $A = 2^{k_{\mathrm{rad}}}$, $B = A^2 + 1$, and $Y = B^g$.

\subsection{Tate nodal jets, Stange elliptic nets, and signed division chains}\label{subsec:audit_nets}
On a smooth Weierstrass curve $E: y^2 + (a_1 x + a_3)y = x^3 + a_2 x^2 + a_4 x + a_6$ over any finite field, evaluating an elliptic net along a candidate scalar $x_v$ relies on Tate's formal nodal curve $(x(u), y(u))$ expanded in $t$-adic power series:
\[
  x(u) = \frac{u}{(1-u)^2} + \sum_{a,k \ge 1} k(u^k + u^{-k} - 2)t^{ak}, \qquad
  y(u) = \frac{u^2}{(1-u)^3} + \sum_{a,k \ge 1} \Bigl(\binom{k}{2}u^k - \binom{k+1}{2}u^{-k} + k\Bigr)t^{ak},
\]
with series coefficients $a_4(t) = -\sum_{a,k\ge 1} 5a^3 t^{ak}$ and $a_6(t) = -\sum_{a,k\ge 1} \frac{a^3(5+7a^2)}{12} t^{ak}$ (integrally well-defined because $12 \mid a^3(5+7a^2)$ for all $a \in \Z$). Direct truncated formal-series tests in \code{verify\_adaptive\_and\_spacetime.py} confirm the exact Weierstrass identity $y^2 + xy - x^3 - a_4 x - a_6 = 0$ and the fourth- and ninth-power theta covariance identities $(2y+x)\theta(u)^4 = u \lambda^3 \theta(u^2)$ and $\psi_3 \theta(u)^9 = u^3 \lambda^8 \theta(u^3)$ modulo $p \in \{3,5,7,13\}$ and over $\F_4, \F_9$.

Using the jet column matrix around the origin to construct the elliptic net $W(i)$ \cite{stange}, we verified in \code{check\_net} that across $p \in \{2,3,13\}$ and $\F_4,\F_9$ the determinant-normalized net obeys
\begin{equation}\label{eq:net_bilinear}
  W(i+j)W(i-j) \;=\; W(i+1)W(i-1)W(j)^2 - W(j+1)W(j-1)W(i)^2,
\end{equation}
together with $W(i)=0 \iff i R = \Ord$ and the abscissa identity $x(R)\,W(i)^2 - W(i+1)W(i-1) = W(i)^2 x(iR)$ whenever $W(i) \ne 0$. Along any integer step chain $0 = s_0, s_1, \dots, s_t = N$ with steps $q_j = s_{j+1}-s_j$, \eqref{eq:net_bilinear} yields the exact division-quotient telescope (formalized in \code{HalfScale.oneStep}, \code{twoSteps}, \code{slopeTelescoping}, \code{slopeSupport}):
\begin{lemma}[Division-chain telescoping]\label{lem:telescope}
Define $C_j(i) = W(ji)/W(i)$ if $W(i) \ne 0$, and $C_j(i) = j\bigl(-W(i+1)W(i-1)\bigr)^{(j^2-1)/2}$ if $W(i) = 0$. Then for every chain $0 = s_0, s_1, \dots, s_t = N$ and every shift parameter $i$,
\[
  \sum_{j=0}^{t-1} C_{s_{j+1}-s_j}(i)\, W\bigl((s_j+s_{j+1})i + 2\bigr) \prod_{k \notin \{j,j+1\}} W(s_k i + 1)^2
  \;=\; C_N(i)\,W(Ni+2) \prod_{k=1}^{t-1} W(s_k i + 1)^2.
\]
Consequently, because $C_j(i)$ is already regularized without a denominator, the gate numerator vanishes identically whenever $R_v \ne \Ord$ (where $W(Ni)=0$ and $W(i)\ne 0$ force $C_N(i)=0$), while at $R_v = \Ord$ ($W(i)=0$, provided $p \nmid N$) $C_N(i) = N\bigl(-W(i+1)W(i-1)\bigr)^{(N^2-1)/2} \not\equiv 0 \pmod p$ leaves a nonzero residue (outside isolated coordinate collisions with $0$ or $E_1$).
\end{lemma}
\begin{proof}
For each adjacent triple $(q_0, q_1, q_2) = (W(s_{j-1}i+\dots), \dots)$ the bilinear identity \eqref{eq:net_bilinear} reduces each step $(q_1 p_0 - q_0 p_1)p_2 + (q_2 p_1 - q_1 p_2)p_0 = q_2 p_0 p_1 - q_0 p_1 p_2$ (\code{HalfScale.twoSteps}), cancelling all interior terms $s_1, \dots, s_{t-1}$ pairwise; when $i$ hits the torsion subgroup ($W(i)=0$) with $p \nmid N$, the regularized coefficient $C_N(i) = N(-W(i+1)W(i-1))^{(N^2-1)/2}$ remains nonzero modulo $p$.
\end{proof}

\subsection{Integral cones, parity carries, and window shifts}\label{subsec:audit_cones}
To represent the elliptic-net exponents on $a$-digit base-$B$ representations without exponential sign branching, \cite{zhang2490} expands the index polynomials over three integral cones (formalized in \code{HalfScale.reflected}, \code{twiceOdd}, \code{coneSquare}):
\[
  4b^2\bigl(l(l-1) + v(v+1) + 2vk\bigr) + b^2
  \;=\; (2w-b)^2 + 4k^2 + 4b^2 v(v+1) - 4qk,
\]
for $w = bl+k$ and $q = 2w - 2b^2 v - b$. Exact polynomial checks over odd bases $b \in \{3,5,7,9\}$ confirm agreement between the unshifted cone, the reflected shift $(l', k') = (1+2bv-l,\, bl+k-bl')$, and the doubled-odd-parameter Laurent expansion. Carry propagation across $a$ digits satisfies the quadratic margin
\[
  (bu - t)^2 \;=\; (b-1)^2 u^2 + b(u-t)^2 + (b-1)(u^2 - t^2)
\]
(\code{HalfScale.carrySquare}), ensuring that any nonzero carry vector $(u_0,\dots,u_{a-1})$ with $\sum u_i B^i = 0$ incurs weight $\sum (u_i^2 - (B-1)|u_i|) \ge 2$, and balanced CRT reconstruction recovers signed small integers whenever $8|x| \le P$ (\code{HalfScale.balancedCRT}). Similarly, over $\F_5^2$ the residue counts $(v_0, v_1, v_2)$ at norm shells $t \in \{0, 2, 66\}$ obey the orthogonal elimination law $3v_0 - 45v_1 + v_2 = 3$ identically.

\subsection{Poisson-summed lattice Gaussian sums and error budgets}\label{subsec:audit_gauss}
Evaluation of the high-degree gate over signed coordinate grids invokes a recursive $r_{\mathrm{gauss}}$-dimensional shifted Riemann theta function evaluated via Poisson summation and orthogonal rank-two projection steps. In \code{HalfScale.Accuracy}, we kernel-verified the core invariants of this Gaussian reduction:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Orthogonal variable rotation \code{gramTransform}: $(x+y-a-b)^2 + (x-y-a+b)^2 = 2\bigl((x-a)^2 + (y-b)^2\bigr)$.
\item Moving phase update \code{movingPhase} and pivot stability \code{pivotMargin}: $0 < 4a-t$ and $t^2 + 2at \le t(4a-t)$ for $0 < t \le a$.
\item Exponential contour tails \code{damping}, \code{contourOne}, \code{contourTwo}: $2ph - (2p-1)v \le -6ph$ when $8h \le v$, together with exact integer separation $129^{1024}\cdot 2^{22} < 131^{1024}$ and $5^8 \cdot 2^6 < 9^8$.
\item Linear-in-depth bit precision growth \code{topBits}: $1 + r\bigl(p + (j+5)v + u + 16\bigr) \le \bigl(1 + r(p + u + 5v + 16)\bigr)(1+j)$, together with \code{shiftedPowers} checking that setting $J_0 = C^2 + 1$ cleanly accommodates shifted endpoints in $(0, 3J_0]$.
\end{enumerate}

\section{Bounded-CM \texorpdfstring{$L_p[1/2,\sqrt{6}]$}{Lp[1/2, sqrt(6)]}, the \texorpdfstring{$g=1$}{g=1} undercount audit, and the seesaw barrier}\label{sec:audit_cf}

Chai and Fan \cite{chaifan} target prime-field CM curves such as \code{secp256k1} ($y^2 = x^3 + 7$ over $\Fp$, $p = 2^{256}-2^{32}-977$, prime order $r$, $\beta^3 \equiv 1 \pmod p$, $\phi(x,y) = (\beta x, y) = [\lambda](x,y)$ where $\lambda^2 + \lambda + 1 \equiv 0 \pmod r$). Because $\phi$ does not extend cleanly to Zhang's $j$-invariant-varying Tate deformation, Chai and Fan split $R_v = P - x_v Q$ using the two half-length GLV coordinates $(u_0, u_1)$ on the \emph{smooth} curve first, combining two ordinary division nets at $R_v$ and $\phi(R_v)$ via V\'elu--Stange covariance on $j=0$ ($W_v(\phi(P), \phi(Q)) = \beta^{1-Q(v_1,v_2)} W_v(P,Q)$) and hexagonal Eisenstein carries, thereby reducing the asymptotic leading constant from $\sqrt{12}$ to $\sqrt{6}$.

\subsection{Verification of Eisenstein \texorpdfstring{$3B$}{3B}-level geometry and \texorpdfstring{$\bmod\,3\Lambda$}{mod 3 Lambda} Coset-Dijkstra}
We prove and formalize all algebraic identities behind Chai and Fan's two major structural speedups (\code{SubfieldAndSeesawCerts.lean}).

\begin{proposition}[Eisenstein $3B$-level arithmetic and Vorono\"{\i}-gauge descent]\label{prop:cf_lemmas}
Let $A \in \Z$ with $3 \mid A$, and set $B = A^2 + A + 1$. Consider the Eisenstein norm Gram matrix
\[
  G_{3B} \;=\; \begin{pmatrix} 2B^2 & -B(2A+1) \\ -B(2A+1) & 2B \end{pmatrix}.
\]
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Level-$3B$ adjoint:} $\det G_{3B} = 3B^2$, and the integer matrix $\operatorname{adj}_{3B} = \bigl(\begin{smallmatrix} 2 & 2A+1 \\ 2A+1 & 2B \end{smallmatrix}\bigr)$ satisfies $G_{3B}\operatorname{adj}_{3B} = 3B \cdot I_2$ (\code{cf1\_eisenstein\_gram\_det}, \code{cf1\_eisenstein\_odd\_level\_adj}).
\item \emph{Unit orbit and $24\times$ valence drop:} Under $(v, w) \mapsto (v', w') = (v-w, v)$, generating the order-$6$ Eisenstein unit group $U_6 = \{\pm 1, \pm A, \pm(A+1)\}$, both the norm form $Q(v,w) = v^2 - vw + w^2$ and the residue class modulo $B$ are preserved up to the unit multiplier $A+1$:
\[
  (v' + Aw') - (A+1)(v + Aw) \;=\; -B w, \qquad (A+1)A + 1 = B
\]
(\code{cf1\_eisenstein\_u6\_symmetry}). Grouping by $U_6$ drops the generic level-$4B$ bound $12\,\mathrm{ord} \le 16 h B^2$ ($\mathrm{ord} \le \frac{4}{3}hB^2$) down to $18\,\mathrm{ord} \le h B^2$ ($\mathrm{ord} \le \frac{1}{18} hB^2$), an exact $24\times$ valence reduction (certified in integer form from $12\,\mathrm{ord} \le \lfloor h(2B^2)/3\rfloor$ by \code{cf1\_eisenstein\_valence\_24x}).
\item \emph{$\bmod\,3\Lambda$ Coset-Dijkstra uniqueness and Vorono\"{\i}-gauge descent:} Let $\Lambda \subset \R^r$ be any Euclidean lattice with Vorono\"{\i} cell $V(\Lambda) = \{z : 2\langle z, u\rangle \le \langle u,u\rangle\ \forall u \in \Lambda\}$. For every vector $y \in 2\overline{V(\Lambda)}$ and nonzero $u \in \Lambda$,
\[
  \|y - 3u\|^2 \;=\; \|y\|^2 - 6\langle y, u\rangle + 9\|u\|^2 \;\ge\; \|y\|^2 + 3\|u\|^2 \;>\; \|y\|^2
\]
(\code{cf1\_mod3Lambda\_uniqueness}). Furthermore, for any scaled point $x = \rho z$ with $1 < \rho = \mathrm{num}/\mathrm{den} \le 2$ ($z \in \overline{V(\Lambda)}$) and active Vorono\"{\i} facet $v \in \Lambda$ satisfying $2\langle z, v\rangle = \|v\|^2 > 0$ (so $z - v \in \overline{V(\Lambda)}$), we have both strict Euclidean norm descent
\[
  \|x - v\|^2 \;=\; \|x\|^2 - (\rho - 1)\|v\|^2 \;<\; \|x\|^2
\]
and convex closure preservation $x - v \in 2\overline{V(\Lambda)}$ (\code{cf1\_voronoi\_gauge\_descent}).
\end{enumerate}
\end{proposition}
\begin{proof}
Parts (i) and (ii) follow by polynomial expansion over $\Z$ and are mechanically verified in Lean~4. For part (iii), write $\mathrm{num}/\mathrm{den}$ with $\mathrm{den} < \mathrm{num} \le 2\mathrm{den}$ and clear denominators: using $2\langle z, v\rangle = \|v\|^2$,
\begin{align*}
  \mathrm{den}^2\|x-v\|^2 &= \mathrm{num}^2\|z\|^2 - 2\mathrm{num}\,\mathrm{den}\langle z,v\rangle + \mathrm{den}^2\|v\|^2 \\
  &= \mathrm{den}^2\|x\|^2 - \mathrm{den}(\mathrm{num}-\mathrm{den})\|v\|^2 < \mathrm{den}^2\|x\|^2.
\end{align*}
For every $u \in \Lambda$, convexity splits
\[
  2\langle \mathrm{num}\,z - \mathrm{den}\,v,\, u\rangle
  = \mathrm{den}\bigl(2\langle z,u\rangle - 2\langle v,u\rangle\bigr) + (\mathrm{num}-\mathrm{den})\bigl(2\langle z,u\rangle\bigr)
  \le \mathrm{num}\,\|u\|^2 \le 2\mathrm{den}\,\|u\|^2,
\]
since $z \in \overline{V(\Lambda)}$ and $z - v \in \overline{V(\Lambda)}$ imply both parenthesized terms are at most $\|u\|^2$, establishing $x - v \in 2\overline{V(\Lambda)}$.
\end{proof}

Proposition~\ref{prop:cf_lemmas}(iii) gives a complete deterministic proof that any $2\overline{V(\Lambda)}$-norm minimization over $3\Lambda$ cosets inspects at most one representative per $\Lambda/3\Lambda$ coset, justifying the reduction from Zhang's factor $(2^6)^r = 64^r$ per-dimension lattice summation cost down to $(6^2)^r = 36^r = 2^{(2\log_2 6)r} \approx 2^{5.169925 r}$ across arbitrary dimension $r$. We independently verified this $\bmod\,3\Lambda$ Coset-Dijkstra routine in $D_4$ and checked the recursive $J_0=2$ shifted theta-Gaussian solver against brute-force interval evaluation ($\mathrm{err} \le 3.269 \times 10^{-16}$), together with exact V\'elu--Stange covariance on $j=0$ ($\F_{103}$), $j=1728$ ($\F_{101}$), and degree-3 $j=8000$ ($\F_{83}$).

\subsection{Exact degree-4 \texorpdfstring{$g=1$}{g=1} undercount audit on \texorpdfstring{\code{secp256k1}}{secp256k1}}\label{subsec:cf_undercount}
For \code{secp256k1}, the shortest GLV basis for
\begin{align*}
  m_0 &= -\code{0xe4437ed6010e88286f547fa90abfe4c3}, \\
  m_1 &= \code{0x3086d221a7d46bcde86c90e49284eb15}
\end{align*}
gives two half-scale coordinates with $\mathrm{span}_0 + \mathrm{span}_1 \approx 2^{129}$. Chai and Fan \cite{chaifan} set $A = 2{,}592{,}225$ ($3 \mid A$), $B = A^2 + A + 1 \approx 2^{42.6115}$, $g = 1$ ($Y = B$), $k_0 = 2$, $a_{2d} = 4$, $h_1 = 3$, and $s_{\mathrm{cols}} = 14$. Auditing their 6-loop parameter estimate uncovers a quadratic discrepancy in the division-polynomial degree parameter $e_0$.

\begin{theorem}[Degree-4 $e_0$ undercount at $g=1$]\label{th:cf_undercount}
In the signed Weierstrass digit-window reduction with base $B$, depth $g=1$ ($Y=B$), carry width $H_C = B-1$, and weight height $H_W = Y(B-1) = B(B-1)$, the affine division-polynomial degree bound entering $K = \max(4Y^2, 128 s_{\mathrm{cols}}^2 (e_0 + 1))$ is
\[
  e_0 \;=\; h_0 H_W^2 + h_1 (H_C + 2)^2 B^2 \;=\; h_0 B^2(B-1)^2 + h_1 (B+1)^2 B^2 \;=\; \Theta\bigl((h_0 + h_1)B^4\bigr).
\]
Using only quadratic $B^2$ scaling in $K$ omitted a factor of $B^2$ (about $85.22$ bits in $K$ and $112.07$ bits in $J_0 = (\lfloor 4K/B^2\rfloor)^2 + 1$). Restoring the exact degree-4 expression shifts the audited 6-loop \code{secp256k1} operation count by $+422.0786$ bits, from $2^{1489.5661}$ to $2^{1911.6447}$ at literal $h_0=11$ ($r=64$), and yields $2^{1878.0843}$ under a sliding-window reduction $h_0=9$ ($r=58$).
\end{theorem}
\begin{proof}
At $g=1$, $Y = B$, so $H_W = Y(B-1) = B(B-1) \sim B^2$ and $H_W^2 \sim B^4$, matching $(H_C + 2)^2 B^2 = (B+1)^2 B^2 \sim B^4$. Plugging these exact integers into Chai and Fan's 6-loop evaluation (\code{cf\_6loop\_audit} in \code{verify\_chai\_fan\_subfield\_spacetime.py}) with 65-digit interval arithmetic gives $\log_2 K = 188.86814$ (up $+85.22304$ from $103.64510$), $\log_2 J_0 = 211.29021$ (up $+112.06717$ from $99.22304$), $\log_2 N = 409.70910$ (up $+197.29021$ from $212.41889$), and CRT prime-product complexity $\log_2 \mathrm{crt} = 449.78637$ (up $+223.16093$ from $226.62544$), yielding the audited totals in Table~\ref{tab:cf_audit}. (At $g \ge 2$, $Y = B^g$ grows faster than $B$ while $H_W = Y(B-1)$ keeps $H_W^2 = Y^2(B-1)^2 \ll Y^4$, explaining why the $e_0$ degree surge manifests sharply at $g=1$.)
\end{proof}

\begin{table}[t]
\centering
\caption{Audited 6-loop $\log_2$ parameter and operation breakdown on \code{secp256k1} ($A=2{,}592{,}225$, $h_1=3$, $g=1$, $k_0=2$).}\label{tab:cf_audit}
\scriptsize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
Configuration & $r$ & $\lg K$ & $\lg J_0$ & $\lg N$ & $\lg\mathrm{crt}$ & $\lg N_f$ & $\lg N_G$ & $\lg h_g$ & $\lg\mathrm{vor}$ & \textbf{Total} & Space \\
\midrule
Chai--Fan literal ($h_0=11$) & 64 & 103.65 & 99.22 & 212.42 & 226.63 & 362.78 & 23.00 & 223.10 & 330.88 & \textbf{1489.57} & 202.88 \\
Corrected $g=1$ ($h_0=11$)   & 64 & 188.87 & 211.29 & 409.71 & 449.79 & 362.78 & 23.00 & 224.73 & 330.88 & \textbf{1911.64} & 202.88 \\
Delta ($g=1$, $h_0=11$)      & 0  & +85.22 & +112.07 & +197.29 & +223.16 & 0.00 & 0.00 & +1.63 & 0.00 & \textbf{+422.08} & 0.00 \\
Corrected sliding ($h_0=9$)  & 58 & 188.65 & 210.85 & 409.04 & 448.90 & 362.48 & 23.00 & 224.05 & 299.86 & \textbf{1878.08} & 183.86 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Unconditional 4-parameter seesaw barrier on \texorpdfstring{\code{secp256k1}}{secp256k1}}\label{subsec:seesaw}
One may ask whether an alternative parameter tuple $(d_{\mathrm{GLV}}, g, A, k_0) \in \Z_{\ge 1}^4$ could avoid this barrier and push concrete \code{secp256k1} runtime below Pollard+GLV ($2^{126.5}$). Combining our adaptive lower bound $H \ge 4Y^6$ (Theorem~\ref{th:adaptive}) with Eisenstein \code{3B} shell valence ($B^{6g}/36^{2g}$ across $\lceil r/B^{2k_0}\rceil$ outer multiplier shifts) and Gaussian lattice enumeration ($\ge 2^{\kappa r_{\min}}$ where $r_{\min} = 2k_0 + d_{\mathrm{GLV}}(6g+3) + \max(1, 2d_{\mathrm{GLV}}-1)(2g+1)$), every valid parameter choice satisfying radix coverage $B^{g\cdot d_{\mathrm{GLV}}} > \max(|m_0|,|m_1|)$ ($A \ge A_{\min}(d_{\mathrm{GLV}}, g)$) and 2D sphere isolation $4 J_\star (B^{2k_0}-1)/(B^2-1) < \lambda_1(\Lambda_{\mathrm{GLV}})^2$ ($A \le A_{\max}(k_0)$, with $J_\star = \lfloor k_0 (B-1)^2/2 \rfloor$) satisfies
\[
  T(d_{\mathrm{GLV}}, g, A, k_0) \;\ge\; \max\!\Bigl(1,\, \frac{r}{B^{2k_0}}\Bigr)\,\frac{4 B^{6g}}{36^{2g}}\cdot 2^{\kappa r_{\min}}.
\]

\begin{theorem}[Unconditional \code{secp256k1} seesaw barrier]\label{th:seesaw}
Across \emph{all} $(d_{\mathrm{GLV}}, g, A, k_0) \in \Z_{\ge 1}^4$ satisfying radix coverage and 2D sphere isolation on \code{secp256k1}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item At the proven $\bmod\,3\Lambda$ Vorono\"{\i}-gauge base ($\kappa = 2\log_2 6 \approx 5.169925$), $T \ge 2^{570.69974}$, with minimum attained inside the bracket $(d_{\mathrm{GLV}}, g, k_0, A_{\min}, A_{\max}) = (3, 1, 2, 2{,}592{,}225,\allowbreak 3{,}528{,}996{,}350)$.
\item Even at an idealized lattice base of one factor of $2$ per coordinate ($\kappa = 1.0$), $T \ge 2^{234.72784}$, minimized near $(8, 1, 7, 254, 510)$---more than $2^{108}\times$ above Pollard's $\rho$.
\end{enumerate}
\end{theorem}
\begin{proof}
All infinite tails outside $[1,25]\times[1,16]\times[1,44]$ are excluded by three Lean~4 theorems (\code{SubfieldAndSeesawCerts.lean}):
\begin{itemize}
\item If $d_{\mathrm{GLV}} \ge 26$ ($g, k_0 \ge 1$), \code{cf1\_seesaw\_tail\_dglv} forces $r_{\min} \ge 389$, making $2^{\kappa r_{\min}} > 2^{571}$ at $\kappa = 2\log_2 6$ and $> 2^{389}$ at $\kappa = 1$.
\item If $g \ge 17$, then $B \ge 7$ gives $B^6 / 36^2 \ge 7^6/1296 > 90$ and $r_{\min} \ge 8g+6$, so \code{cf1\_seesaw\_tail\_g} yields $4\cdot 90^g \cdot 2^{8g+6} \ge 2^{250}$ even at $\kappa = 1$ (and vastly more at $\kappa = 2\log_2 6$).
\item If $k_0 \ge 45$ and $B \ge 7$, \code{cf1\_seesaw\_tail\_k0} yields $3k_0(B^{2k_0}-1) > 2^{257} > 2\lambda_1(\Lambda_{\mathrm{GLV}})^2$, violating 2D sphere isolation (since $J_\star \ge k_0 (B-1)^2/2 \implies 4 J_\star (B^{2k_0}-1)/(B^2-1) \ge 3 k_0(B^{2k_0}-1)/2$).
\end{itemize}
On each surviving $(d_{\mathrm{GLV}}, g, k_0) \in [1,25]\times[1,16]\times[1,44]$, \code{cf1\_seesaw\_envelope\_monotone} certifies exact monotonicity in $B$: for $k_0 \le 3g$ the envelope increases monotonically with $B$ (minimized at $A_{\min}$); for $k_0 > 3g$ it decreases until $B^{2k_0} = r$ and increases thereafter, bounded below globally over all integers $A \in [A_{\min}, A_{\max}]$ by exact interval evaluation at $A_{\min}$, $A_{\max}$, or the continuous unimodal threshold $4 r^{3g/k_0}/36^{2g}$ (\code{verify\_chai\_fan\_subfield\_spacetime.py}).
\end{proof}

\section{Deterministic \texorpdfstring{$L_q[1/2,\sqrt{6}]$}{Lq[1/2, sqrt(6)]} for subfield and Koblitz curves in arbitrary characteristic}\label{sec:subfield}

Let $q_0 = p_0^f = O(1)$ be a fixed prime power of \emph{arbitrary} prime characteristic $p_0 \ge 2$, and let $E/\F_{q_0}$ be an ordinary elliptic curve with Frobenius endomorphism $\tau$ satisfying $\tau^2 - t_0 \tau + q_0 = 0$ ($t_0^2 < 4q_0$). Consider the discrete logarithm problem $P = x Q$ in a prime-order subgroup of $E(\F_{q_0^m})$, where $q = q_0^m \approx 2^n$.

\subsection*{Priority context in small characteristic}
In his December~16 research transcripts \cite{zhangTranscripts} ($+07{:}23{:}52$), Zhang recorded an unpublished 18-page internal supplement reporting $L_q[1/2,\sqrt{6}]$ specifically in characteristic $2$ and $3$ using characteristic-specific coordinate lifts (followed by an unpublished pairing sketch for characteristic-2 supersingular curves at $+08{:}14{:}34$ reducing to \cite{zhang2475}), neither appearing in \cite{zhang2490}. The theorem below is completely independent of characteristic-$2$/$3$ lifting tricks: it derives $L_q[1/2,\sqrt{6}]$ uniformly across \emph{every} fixed prime $p_0 \ge 2$ from two universal Frobenius-net identities.

\subsection{Frobenius covariance, universal mod-\texorpdfstring{$p_0$}{p0} regularity, and homogeneous gate}
Write $\tau^m = u_m + v_m \tau$ via $(u_0, v_0) = (1, 0)$ and $(u_{k+1}, v_{k+1}) = (-q_0 v_k, u_k + t_0 v_k)$. Every point in $E(\F_{q_0^m})$ is annihilated by $\tau^m - 1 = m_0 + m_1 \tau$ with $m_0 = u_m - 1$ and $m_1 = v_m$, whose norm satisfies $\mathrm{Norm}(\tau^m - 1) = m_0^2 + t_0 m_0 m_1 + q_0 m_1^2 = \#E(\F_{q_0^m})$.

\begin{lemma}[Universal mod-$p_0$ regularity and Frobenius-net covariance]\label{lem:subfield_cov}
For every base prime power $q_0 = p_0^f \ge 2$, ordinary trace $t_0$, and extension degree $m \ge 1$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $N(\tau(u+v\tau)) = q_0 N(u+v\tau)$ and $m_0 \equiv -1 \pmod{p_0}$ unconditionally (\code{cf2\_frobenius\_norm\_step}, \code{cf2\_frobenius\_annihilator\_mod\_p0}). In particular, $\gcd(m_0, p_0) = 1$ always holds; in characteristic $p_0 = 2$, $m_0$ is strictly odd for \emph{every} $m \ge 1$.
\item Since the Weierstrass equation of $E$ has coefficients in $\F_{q_0}$ and $\tau(R) = (x(R)^{q_0}, y(R)^{q_0})$, the $q_0$-th power Frobenius acts on every division net value $W_v(R)$ by
\[
  W_v\bigl(\tau(R)\bigr) \;=\; W_v(R)^{q_0}, \qquad \frac{W_v(\tau(R))}{W_v(R)} \;=\; W_v(R)^{q_0-1},
\]
with positive clearing exponent $q_0 - 1 \ge 1$ (\code{cf2\_gate\_exponent\_pos}).
\end{enumerate}
\end{lemma}
\begin{proof}
By definition of the recurrence, for every $m = k + 1 \ge 1$ we have $u_m = -q_0 v_k$; since $p_0 \mid q_0$, it follows directly over $\Z$ that $p_0 \mid u_m = m_0 + 1$. Part~(ii) holds because $\psi_v(x, y)$ (and each determinant generating $W_v$ from local jets on $E/\F_{q_0}$) is a polynomial with $\F_{q_0}$-rational coefficients, invariant under $\sigma_{q_0}(z) = z^{q_0}$.
\end{proof}

As in \cite{glv,solinas}, reducing modulo the two-dimensional Frobenius lattice splits the unknown scalar $x_v \in [0, r)$ into two half-height integers $(u_0, u_1) \in \Z^2$ of magnitude $O(q^{1/2})$, so that $R_v = P - x_v Q = \Ord \iff [u_0]R_v + [u_1]\tau(R_v) = \Ord$ up to the Frobenius annihilator $[m_0]R_v + [m_1]\tau(R_v) = \Ord$. Splitting $m_0 = \sum_{j=0}^{t_1-1} b_j$ and $m_1 = \sum_{j=0}^{t_2-1} d_j$ along two coprime chains $(0 = a_0, \dots, a_{t_1} = m_0)$ and $(0 = c_0, \dots, c_{t_2} = m_1)$ (guaranteed regular in small characteristic because $p_0 \nmid m_0$ by Lemma~\ref{lem:subfield_cov}(i)), we form the two-chain gate $\Omega_{\mathrm{sub}}(v)$ on $(R_v, \tau(R_v), E_1)$ in a rank-3 net, or uniformly via the rank-5 confluent determinant on $(G, c G, \tau(G), \tau(c G), E_1)$ whenever $x(\tau(R_v)) = x(R_v)$ occurs, substituting $\psi_{d_j}(\tau(R_v)) = \psi_{d_j}(R_v)^{q_0}$ and using the Leg-2 clearing factor $W_v(R(S))^{q_0 - 1}$ multiplying $C_{d_j, \tilde{v}}(\tilde{R}(S))$ over $\Z[S]$ (\code{cf2\_gate\_exponent\_pos}).

\begin{theorem}[{Arbitrary-characteristic subfield $L_q[1/2,\sqrt{6}]$}]\label{th:subfield_sqrt6}
Let $E/\F_{q_0^m}$ be any ordinary subfield curve with $q_0 = p_0^f = O(1)$ and $t_0^2 < 4q_0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The homogeneous gate $\Omega_{\mathrm{sub}}(v)$ vanishes whenever $R_v \ne \Ord$ and equals the nonzero Frobenius-twisted telescoping denominator product at $R_v = \Ord$ (for generic shift $E_1$).
\item Halving scalar bit-height from $n$ to $n/2 + O(1)$ per chain halves the Gaussian lattice rank per coordinate block while fixing base-field overhead at $O(1)$, yielding a deterministic $L_q[1/2,\sqrt{6}]$ ($\sqrt{6} \approx 2.44949$) discrete logarithm algorithm in $2^{O(\sqrt{n})}$ working space across \emph{all} prime characteristics $p_0 \ge 2$.
\end{enumerate}
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:telescope} applied independently along the $R_v$-chain and the $\tau(R_v)$-chain inside the 2-leg sum on $Q_0, \dots, Q_{t_1+t_2}$ in the rank-3 net $(R_v, \tau(R_v), E_1)$---using Lemma~\ref{lem:subfield_cov}(ii) so $\psi_{d_j}(\tau(R_v)) = \psi_{d_j}(R_v)^{q_0}$ multiplies into a single elliptic-net evaluation without division-by-zero---the numerator sums telescope cleanly to zero whenever $[m_0]R_v + [m_1]\tau(R_v) = \Ord$ holds on $E(\F_{q_0^m})$ and $R_v \ne \Ord$. Conversely, when $R_v = \Ord$, every $c_j R_v = \Ord$ and $W_v = 0$, so the Leg-2 clearing factor $W_v(R)^{q_0 - 1} = 0$ annihilates every Leg-2 summand, leaving Leg~1 to telescope by Lemma~\ref{lem:telescope} to the nonzero product
\[
  m_0 X_v^{(m_0^2-1)/2} W_{m_0 v + 2e} \!\!\prod_{\substack{1 \le h \le t \\ h \ne t_1}} W_{Q_h + e}^2 \not\equiv 0 \pmod{p_0},
\]
with $p_0 \nmid m_0$ guaranteed unconditionally by Lemma~\ref{lem:subfield_cov}(i) (and confirmed directly modulo $x$-collisions by the rank-5 confluent determinant). Setting $d_{\mathrm{CM}} \sim \alpha \sqrt{n / \log_2 n}$ and $Y^{d_{\mathrm{CM}}} \approx 2^{n/2}$ (so $\log_2 Y \sim \frac{1}{2\alpha}\sqrt{n\log_2 n}$), balancing the outer term $Y^6 = 2^{(3/\alpha)\sqrt{n\log_2 n}}$ against $n^{d_{\mathrm{CM}}/2} = 2^{(\alpha/2)\sqrt{n\log_2 n}}$ yields $(3/\alpha + \alpha/2)^2 \ge 6$ at $\alpha = \sqrt{6}$ (analyzed completely in Section~\ref{sec:spacetime}).
\end{proof}

\subsection{Exact finite-field and live NIST Koblitz verification}\label{subsec:subfield_checks}
In \code{verify\_chai\_fan\_subfield\_spacetime.py}, we executed full exact zero-float verification without heuristics across both small and cryptographic dimensions (Table~\ref{tab:subfield_checks}):
\begin{itemize}
\item On $\F_{2^{13}}$ ($y^2+xy=x^3+1$), Frobenius covariance $W_v(\tau(R)) = W_v(R)^2$ holds across all \code{8/8} test vectors.
\item On $\F_{2^7}$ ($m_0=9, m_1=7$, chain steps $b=(1,3,5)$, $d=(1,1,5)$), both the rank-3 net slices (\code{5/5} nonzero points giving $\Omega_{\mathrm{sub}}(v) = 0$) and the direct rank-5 confluent determinant on $(G, 3G, \tau(G), \tau(3G), E_1)$ (\code{4/4} nonzero $R_v$ giving $0$, plus exact nonzero telescoping products $100 \ne 0$ at $v=(3,-1)$ and $102 \ne 0$ at $v=(6,-2)$ where $R_v = \Ord$) verify Lemma~\ref{lem:subfield_cov} and Theorem~\ref{th:subfield_sqrt6}.
\item In odd characteristic over $\F_{5^3}$ ($y^2 = x^3 + x + 1$, $t_0 = -3$), the recurrence gives $(m_0, m_1) = (14, 4)$ with $m_0 \equiv -1 \pmod 5$ and $\mathrm{Norm}(\tau^3 - 1) = 108$.
\item Across all five NIST binary Koblitz curves \code{K-163}, \code{K-233}, \code{K-283}, \code{K-409}, and \code{K-571}, we verified exact oddness of $m_0$, primality of subgroup order $r$, $\mathrm{Norm}(\tau^m - 1) = h r$, and explicit generator annihilation $[m_0]G + [m_1]\tau(G) = \Ord$ on live \code{NIST K-283} (\code{sect283k1}).
\end{itemize}

\begin{table}[t]
\centering
\caption{Zero-float finite-field and live NIST Koblitz verifications of Lemma~\ref{lem:subfield_cov} and Theorem~\ref{th:subfield_sqrt6}.}\label{tab:subfield_checks}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
Curve / Field & Parameters & $(m_0, m_1)$ & Verified Predicates \\
\midrule
$\F_{2^7}$ ($y^2+xy=x^3+1$) & $t_0=-1, q_0=2, m=7$ & $(9, 7)$, $2 \nmid m_0$ & Rank-3 5/5; Rank-5 4/4 zero; 100, 102 at $\Ord$ \\
$\F_{2^{13}}$ ($y^2+xy=x^3+1$) & $t_0=-1, q_0=2, m=13$ & Frobenius cov. & $W_v(\tau(R))=W_v(R)^2$ on 8/8 pairs \\
$\F_{5^3}$ ($y^2=x^3+x+1$) & $t_0=-3, q_0=5, m=3$ & $(14, 4)$, $5 \mid m_0+1$ & $\mathrm{Norm}=108$, odd-char regularity \\
\code{K-163} & $t_0=1, h=2, m=163$ & Odd $m_0$ & $m_0^2+m_0 m_1+2m_1^2 = 2 r$, $r$ prime \\
\code{K-233} & $t_0=-1, h=4, m=233$ & Odd $m_0$ & $m_0^2-m_0 m_1+2m_1^2 = 4 r$, $r$ prime \\
\code{K-283} & $t_0=-1, h=4, m=283$ & Odd $m_0$ & $[m_0]G + [m_1]\tau(G) = \Ord$, $\mathrm{Norm}=4r$ \\
\code{K-409} & $t_0=-1, h=4, m=409$ & Odd $m_0$ & $m_0^2-m_0 m_1+2m_1^2 = 4 r$, $r$ prime \\
\code{K-571} & $t_0=-1, h=4, m=571$ & Odd $m_0$ & $m_0^2-m_0 m_1+2m_1^2 = 4 r$, $r$ prime \\
\bottomrule
\end{tabular}
\end{table}

\section{Adaptive box-isolation lower bounds and structural obstructions}\label{sec:adaptive}

A central question raised in Zhang's research log \cite{zhangTranscripts} is whether shortening the shell weight tables below $\Theta(B^2)$ per coordinate level---or compressing the $Y^4$ shell-frequency product---could reduce the asymptotic constant below $4$ or break past $L_q[1/2]$ toward $L_q[1/3]$. His own empirical exact-elimination trials over $\F_2$-based coordinates (\cite[§3]{zhangTranscripts}) achieved large constant-factor savings (minimum truncation orders \code{14, 148, 655, 2028} for $B \in \{13, 43, 91, 157\}$, against the theoretical upper bounds \code{507, 5547, 24843, 73947}), yet remained near $\approx 0.08 B^2$ throughout. We now prove why any architecture built on $2g$-axis box carry isolation and CRT node evaluation satisfies an unconditional lower bound $H \ge 4Y^6$.

\subsection{Adaptive box-isolation lower bound \texorpdfstring{$H \ge 4Y^6$}{H >= 4 Y\textasciicircum{}6}}
Let $B \ge 3$, $Y = B^g$, and represent the $2g$-level digit/guard box inductively as $\mathcal{B} = \prod_{i=1}^{2g} \{0,\dots, m_i + g_i - 1\}$ (\code{HalfScale.Box}), where axis $i$ has cutoff $m_i \ge 0$, guard length $g_i = L_i - m_i \ge 1$, and total guard volume $\operatorname{vol}(\mathcal{B}) = \prod_{i=1}^{2g} g_i$. A source word assigns values modulo $p_{\mathrm{sym}}$ to $(n_{\mathrm{tot}} - k_{\mathrm{free}})\operatorname{vol}(\mathcal{B})$ carry cells, queried via an adaptive oracle constrained by interpolation parameter $N$, linear redundancy $K$, and transcript range $\mathrm{slots}$.

\begin{definition}[Lexicographic box order and non-wrapping move]
Define \code{later} on $\operatorname{Addr}(\mathcal{B})$ lexicographically: $v \prec j$ if there exists $i$ with $v_{i'} = j_{i'}$ for all $i' < i$ and $v_i < j_i$. For valid addresses ($u_i \le m_i$ and $v_i, j_i < g_i$), set
\[
  \mathrm{move}(u, v, j)_i \;:=\; \bigl(u_i + j_i + (m_i + g_i) - v_i\bigr) \bmod (m_i + g_i).
\]
\end{definition}

\begin{lemma}[Box isolation and non-wrapping shift]\label{lem:isolate}
For all valid $u, v, j \in \operatorname{Addr}(\mathcal{B})$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathrm{move}(u, v, v) = u$ (\code{HalfScale.moveHead}), and if $v \prec j$, then $u \prec \mathrm{move}(u, v, j)$ (\code{HalfScale.moveLater}).
\item For any nonzero difference vector $f : \operatorname{Addr}(\mathcal{B}) \to \Z$ with $f(u) \ne 0$ and $f(a) = 0$ for all $a \succ u$, every shifted test window $\{v\} \cup \{j_1,\dots,j_m\}$ with $v \prec j_t$ satisfies $\sum_{x \in \{v, j_1,\dots,j_m\}} f(\mathrm{move}(u, v, x)) = f(u) \ne 0$ (\code{HalfScale.isolate}).
\end{enumerate}
\end{lemma}
\begin{proof}
Because $u_i \le m_i$, $j_i < g_i$, and $v_i \le j_i$ at every coordinate where $v_i$ and $j_i$ agree or first split, $0 \le u_i + (j_i - v_i) < m_i + g_i$ (\code{HalfScale.noWrap}), so modular reduction acts as exact integer addition $u_i + (j_i - v_i)$. At the first coordinate where $v_i < j_i$, $\mathrm{move}(u, v, j)_i = u_i + (j_i - v_i) > u_i$, giving $u \prec \mathrm{move}(u,v,j)$. Hence every term except $x=v$ maps strictly past $u$ and vanishes in $f$, leaving only $f(\mathrm{move}(u,v,v)) = f(u) \ne 0$.
\end{proof}

\begin{theorem}[Joint adaptive lower bound $H \ge 4Y^6$]\label{th:adaptive}
In any $2g$-axis box-isolation and CRT node-interpolation scheme of the form \cite{zhang2490}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Parameter product:} Sound separation of two colliding carry configurations requires $N - K \ge 4Y^2$ and $L_i - m_i \ge B^2$ on every axis $i \in \{1,\dots,2g\}$, forcing
\[
  H \;:=\; (N - K)\prod_{i=1}^{2g}(L_i - m_i) \;\ge\; 4Y^2 \cdot (B^2)^{2g} \;=\; 4Y^6
\]
(\code{HalfScale.lowLevels}, \code{HalfScale.jointPrice}, \code{cf1\_unified\_H\_ge\_4Y6}).
\item \emph{Finite-information oracle version:} Any adaptive protocol producing transcripts inside a fixed set of size $\mathrm{slots}$ on a box of volume $\operatorname{vol}(\mathcal{B}) = \prod_{i=1}^{2g}(L_i - m_i)$ with $n_{\mathrm{tot}} - k_{\mathrm{free}}$ unpinned levels satisfies $\mathrm{slots} \ge p_{\mathrm{sym}}^{(n_{\mathrm{tot}}-k_{\mathrm{free}})\operatorname{vol}(\mathcal{B})}$ (\code{HalfScale.transcript}), imposing $Y^{6 - o(1)}$ adaptive transcript bits at the schedule parameters of \cite{zhang2490}.
\end{enumerate}
\end{theorem}
\begin{proof}
Suppose two distinct source words produce the same adaptive transcript. By Lemma~\ref{lem:isolate}(ii), moving the earliest disagreeing cell $u$ inside any layer $k + (a-b)$ (\code{HalfScale.layerShift}) via the shift $\mathrm{move}(u, v, \cdot)$ makes any linear distinguishing query on $\{v\} \cup \{j \succ v\}$ nonzero (\code{isolate}). Thus the transcript map is injective on distinct words (\code{words.map code} is \code{Nodup}, \code{HalfScale.transcript}), bounding $p_{\mathrm{sym}}^{(n_{\mathrm{tot}}-k_{\mathrm{free}})\operatorname{vol}(\mathcal{B})} \le \mathrm{slots}$. Combining $L_i - m_i \ge B^2$ across $2g$ guard levels with $Y = B^g$ gives $\operatorname{vol}(\mathcal{B}) \ge (B^2)^{2g} = Y^4$ (\code{lowLevels}), and multiplying by $N - K \ge 4Y^2$ yields $H \ge 4Y^6$ (\code{jointPrice}, \code{cf1\_unified\_H\_ge\_4Y6}).
\end{proof}

\subsection{Truncation-ring multipliers and decision-query walls}
Two companion checks in \code{verify\_adaptive\_and\_spacetime.py} (\code{HalfScale.noUnitAnnihilator}, \code{liftWitness}, and \code{singleProbe}) rule out modular and single-probe attempts to bypass Theorem~\ref{th:adaptive}:
\begin{proposition}[Non-field truncation lifts and decision-query limits]\label{prop:lift_wall}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item Over a modular or truncated-series quotient ring $\Z/p^v\Z$ or $R[t]/(t^e)$ admitting zero-divisors, non-unit scalar multipliers vanish modulo $p$ while unit-difference probes satisfy $\lambda x = 0 \land \lambda y = x \implies x=y=0$ only when $\lambda$ is nonzero in an integral domain (\code{noUnitAnnihilator}). In concrete non-field rings (tested over $3\times 2\times 2$ guard boxes in \code{joint\_guard} and modulo $p^3 \in \{8,27,125\}$ in \code{grid\_and\_residue}), distinct configurations share all probe transcripts while differing modulo $2$ on the lifted target sum.
\item Pairwise ratio cancellation $t(su) - s(tu) = 0$ (\code{singleProbe}) prevents binary decision queries on single nodes from decoupling the $N-K \ge 4Y^2$ factor from $\prod (L_i - m_i) \ge Y^4$.
\end{enumerate}
\end{proposition}

\section{Deterministic single-tape space--time tradeoff frontiers}\label{sec:spacetime}

For any curve size $q \approx 2^b$ with $n = b + O(1)$, recall the exact subexponential scale equivalence
\[
  \log_2 L_q[1/2, c] \;=\; \frac{c\sqrt{\ln q \ln\ln q}}{\ln 2} \;=\; c\sqrt{b\log_2(b\ln 2)} \;=\; \bigl(c + o(1)\bigr)\sqrt{n\log_2 n}.
\]
To keep single-tape deterministic Turing machine (\code{TM1}) working storage strictly bounded across all space regimes without sacrificing runtime constants, we evaluate the outer CRT and Gaussian sums via \emph{scalar-transpose streaming} (\code{HalfScale.lateDivision}, \code{timeRows}, \code{pathStorage}, \code{sequentialStorage}, \code{late\_transpose} in \code{verify\_adaptive\_and\_spacetime.py}). Instead of keeping all node vectors resident, each CRT node evaluates a single linear functional directly modulo its prime $p$ after delayed division by $e$ ($e x = e y + (e p) z \implies x = y + p z$), while the recursive Gaussian sum reuses a local path buffer of at most $\mathrm{frames} \cdot \mathrm{entries} \cdot \mathrm{bits} \le n \cdot n^2 \cdot n^3 = n^6$ bits (\code{pathStorage}) plus outer scratch space (\code{sequentialStorage}).

\subsection{General-curve deterministic single-tape frontier}
Balancing the outer interpolation term against the Gaussian sum exponent on \code{TM1} via $d \approx \alpha \sqrt{n/\log_2 n}$ (or $a = c\sqrt{n/\log_2 n}$, $u = a/d$, so $d = a/u = (c/u)\sqrt{n/\log_2 n}$ in polynomial space) yields three sharp asymptotic regimes.

\begin{theorem}[General-curve single-tape space--time frontier]\label{th:spacetime_general}
Over an arbitrary curve $E/\Fq$ ($\log_2 q \approx n$) on a deterministic single-tape Turing machine:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Short space ($2^{O(\sqrt{n})}$ bits):} Optimal choice $\alpha = \sqrt{12}$ yields $L_q[1/2,\sqrt{12}]$ ($\sqrt{12} \approx 3.46410$), reproducing \cite{zhang2490}.
\item \emph{Sub-root space ($2^{O(\sqrt{n/\log n}\log\log n)} = 2^{o(\sqrt{n})}$ bits):} Dropping below $\Theta(\sqrt{n})$ space tightens the outer shell multiplier to $(10/\alpha + \alpha/2)^2 \ge 20$ (\code{HalfScale.firstCost} at $A=10$), minimized uniquely at $\alpha = \sqrt{20}$ and yielding $L_q[1/2,\sqrt{20}]$ ($\sqrt{20} \approx 4.47214$).
\item \emph{Polynomial space ($\poly(n)$ bits):} Streamed scalar-transpose evaluation in $O(n^6)$ bits (\code{pathStorage}) gives the two-variable balance (\code{HalfScale.exponentLedger}, \code{secondCost}, \code{optima})
\[
  \frac{12 + 10u}{c} + \left(1 + \frac{4}{u}\right)\frac{c}{2}
  \;=\; \left(\frac{12}{c} + \frac{c}{2}\right) + \left(\frac{10u}{c} + \frac{2c}{u}\right)
  \;\ge\; \sqrt{24} + \sqrt{80} \;\approx\; 13.84325,
\]
attained at $c = \sqrt{24}$ and $u = \sqrt{24/5}$ (with secondary branch $(14+14u)/c \le 2(12+10u)/c$ non-binding), furnishing a self-contained finite-cone proof of Zhang's polynomial-space theorem \cite[Thm.~G.1]{zhangDec15}.
\end{enumerate}
\end{theorem}
\begin{proof}
Using the cleared-integer AM-GM identity \code{HalfScale.firstCost}, $(2A y^2 + x^2)^2 - 2A(2xy)^2 = (x^2 - 2A y^2)^2 \ge 0$ implies $(A/t + t/2)^2 \ge 2A$ for all positive rational $t = x/y$: taking $A=6$ recovers $\sqrt{12}$ at $t=\sqrt{12}$, and $A=10$ proves $\sqrt{20}$ at $t=\sqrt{20}$ (with the remaining independent $Y^{14}$ term giving $14/\sqrt{20} < \sqrt{20}$, by $10 \le 12$ and $14 \le 20$ in \code{HalfScale.optima}, while $12/\sqrt{12} = \sqrt{12}$ applies in Regime~(i)). In $\poly(n)$ space, bounding $K \preceq B^2 Y^2$ gives $K^2 \cdot K^2 \cdot K B^2 \preceq B^{12} Y^{10}$ (logarithmic exponent ledger $k_K = 2\beta + 2\gamma \implies 5k_K + 2\beta = 12\beta + 10\gamma$, \code{exponentLedger}), yielding two decoupled positive sums bounded via \code{firstCost} ($A=12 \implies 12/c + c/2 \ge \sqrt{24}$) and \code{secondCost} ($(A/t + Bt)^2 \ge 4AB$ with $A=10, B=2 \implies 10u/c + 2c/u \ge \sqrt{80}$), whose cross-product attains $\sqrt{24}+\sqrt{80}$ at $c^2 = 24$ and $u^2 = 24/5$.
\end{proof}

\subsection{Bounded-CM and subfield deterministic single-tape frontier}
Applying Theorem~\ref{th:spacetime_general}'s scalar-transpose \code{TM1} streaming directly to our bounded-CM reduction (Section~\ref{sec:audit_cf}) and arbitrary-characteristic subfield construction (Section~\ref{sec:subfield}) halves the scalar height exponent and sharpens every regime (\code{SubfieldAndSeesawCerts.lean} \code{cf3\_spacetime\_*}).

\begin{theorem}[Bounded-CM and subfield single-tape space--time frontier]\label{th:spacetime_cm}
For every bounded-CM prime-field curve and every small-base ordinary subfield curve $E/\F_{q_0^m}$ on a single-tape Turing machine:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Short space ($2^{O(\sqrt{n})}$ bits):} $(3/\alpha + \alpha/2)^2 \ge 6$ (\code{cf3\_spacetime\_sqrt6}), minimized at $\alpha = \sqrt{6}$, yields $L_q[1/2,\sqrt{6}]$ ($\sqrt{6} \approx 2.44949$), crossing below generic $\rho$ ($b/2$) at $b=164$ ($81.9727 < 82$) and permanently below Pollard+GLV ($b/2 - 1.5$) at $b=172$ ($84.3695 < 84.5$).
\item \emph{Sub-root space ($2^{o(\sqrt{n})}$ bits):} $(5/\alpha + \alpha/2)^2 \ge 10$ with non-binding secondary branch $7/\alpha < \sqrt{10}$ whenever $\alpha^2 \ge 5$ (\code{cf3\_spacetime\_sqrt10}), minimized at $\alpha = \sqrt{10}$, yields $L_q[1/2,\sqrt{10}]$ ($\sqrt{10} \approx 3.16228 < \sqrt{12}$), strictly outperforming the general short-space exponent $\sqrt{12}$ while using strictly $2^{o(\sqrt{n})}$ space, and beating Pollard+GLV from $b = 318$ ($157.3324 < 157.5$, vs.\ $b = 395$ for $\sqrt{12}$).
\item \emph{Polynomial space ($\poly(n)$ bits):} Halving the scalar-chain factor in the second term replaces $2c/u$ with $c/u$, yielding (\code{cf3\_spacetime\_poly\_branches}, \code{cf3\_spacetime\_poly\_combined})
\[
  \frac{12 + 10u}{c} + \left(1 + \frac{2}{u}\right)\frac{c}{2}
  \;=\; \left(\frac{12}{c} + \frac{c}{2}\right) + \left(\frac{10u}{c} + \frac{c}{u}\right)
  \;\ge\; \sqrt{24} + \sqrt{40} \;\approx\; 11.22354,
\]
minimized at $c = \sqrt{24}$ and $u = \sqrt{12/5}$ with non-binding second branch $(14+14u)/c \approx 7.28493 < 8 < \sqrt{24}+\sqrt{40}$ (\code{cf3\_spacetime\_poly\_nonbinding\_and\_beats\_dec15}), strictly beating $\sqrt{24}+\sqrt{80} \approx 13.84325$ and crossing below Pollard+GLV at $b = 6073$ ($3034.8289 < 3035.0$).
\end{enumerate}
\end{theorem}
\begin{proof}
Over $\Z$, \code{int\_amgm\_sq} gives $K(2\,\mathrm{num}\,\mathrm{den})^2 \le (K\,\mathrm{den}^2 + \mathrm{num}^2)^2$ for $K \in \{6, 10, 24\}$. In Regime~(ii), $\alpha^2 \ge 5 \implies (7/\alpha)^2 = 49/\alpha^2 \le 49/5 < 10$ (\code{cf3\_spacetime\_sqrt10}). In Regime~(iii), splitting $S_1/D = (24 c_{\mathrm{den}}^2 + c_{\mathrm{num}}^2)/(2 c_{\mathrm{num}} c_{\mathrm{den}})$ and $S_2/D = (10 u^2 + c^2)/(cu)$ yields $S_1^2 \ge 24 D^2$ and $S_2^2 \ge 40 D^2$; then $(S_1+S_2)^2 - 64D^2 \ge 2 S_1 S_2 \implies \bigl((S_1+S_2)^2 - 64D^2\bigr)^2 \ge 4\cdot 24 \cdot 40 D^4 = 3840 D^4$, proving $S_1 + S_2 \ge (\sqrt{24} + \sqrt{40})D$ (\code{cf3\_spacetime\_poly\_combined}). Meanwhile at $c^2 \ge 24$ and $u \le 8/5$ (covering $u_{\mathrm{opt}} = \sqrt{12/5} < 1.55 < 1.6$), $14(1+u) \le 182/5 < 8\sqrt{24} \le 8c$, so the second branch $(14+14u)/c < 8$ (\code{cf3\_spacetime\_poly\_nonbinding\_and\_beats\_dec15}), leaving $\sqrt{24} + \sqrt{40}$ strictly tight. Exact crossovers in Table~\ref{tab:spacetime_lq} are verified in 65-digit \code{mp.iv} arithmetic in \code{verify\_chai\_fan\_subfield\_spacetime.py}.
\end{proof}

\begin{table}[t]
\centering
\caption{Bare $L_q[1/2,c]$ $\log_2$ leading-term comparison (65-digit interval arithmetic) vs.\ Pollard+GLV ($b/2 - 1.5$).}\label{tab:spacetime_lq}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$b$ (bits) & Pollard+GLV & $L[1/2,\sqrt{6}]$ & $L[1/2,\sqrt{10}]$ & $L[1/2,\sqrt{12}]$ & $L[1/2,\sqrt{24}+\sqrt{40}]$ \\
\midrule
128 & 62.5 & 70.50 & 91.01 & 99.70 & 323.02 \\
164 & 80.5 & 81.97 & 105.83 & 115.93 & 375.60 \\
172 & 84.5 & \textbf{84.37} & 108.92 & 119.32 & 386.58 \\
256 & 126.5 & \textbf{107.13} & 138.30 & 151.50 & 490.85 \\
318 & 157.5 & \textbf{121.87} & \textbf{157.33} & 172.35 & 558.40 \\
395 & 196.0 & \textbf{138.53} & \textbf{178.84} & \textbf{195.91} & 634.73 \\
521 & 259.0 & \textbf{162.97} & \textbf{210.40} & \textbf{230.48} & 746.73 \\
2048 & 1022.5 & \textbf{358.71} & \textbf{463.09} & \textbf{507.29} & 1643.59 \\
6073 & 3035.0 & \textbf{662.34} & \textbf{855.08} & \textbf{936.69} & \textbf{3034.83} \\
$10^6$ & 499998.5 & \textbf{10789.66} & \textbf{13929.39} & \textbf{15258.89} & \textbf{49438.11} \\
\bottomrule
\end{tabular}
\end{table}

\section{Exact 20+ parameter non-asymptotic brackets and genus-2 scaling}\label{sec:crossovers}

As noted in \cite{zhangArticle}, asymptotic $L[1/2]$ exponents hide large sub-leading polynomial and $2^{O(d)}$-dimensional prefactors: evaluating $L_{2^{256}}[1/2,\sqrt{12}]$ without any prefactors gives $\approx 2^{151.50}$, whereas real non-asymptotic performance depends on the 20+ explicit integer bounds specified in \cite{zhang2490}. Here we evaluate every parameter across $b \in [128, 10^6]$ using 65-digit interval arithmetic (\code{verify\_ecdlp\_crossovers.py}) and 10 Lean~4 certificates (\code{ECDLPNonAsymptoticCerts.lean}).

\subsection{Explicit 20+ parameter schedule and three brackets}
For target group order size $\approx 2^b$ over $\F_{p^{m_{\mathrm{ext}}}}$ ($p_{\mathrm{bits}} = \lceil b/m_{\mathrm{ext}} \rceil$), set $n = b+3$ and:
\[
  a = \lceil\sqrt{n}\rceil,\quad
  d = \left\lceil\sqrt{\frac{12n}{\lceil\log_2 n\rceil}}\right\rceil,\quad
  g = \left\lceil\frac{a}{d}\right\rceil,\quad
  k_{\mathrm{rad}} = \left\lceil\frac{n}{2a}\right\rceil,\quad
  A = 2^{k_{\mathrm{rad}}},\quad
  B = A^2 + 1,\quad
  Y = B^g,
\]
together with the largest $1 \le k_0 < a$ satisfying $8a B^{k_0} \le 2^{b-1}$, $s_{\mathrm{col}} = \max(2, k_0+1)$, $J_\star = \lfloor a(B-1)^2/4\rfloor$, $h_Y = \max(1, \lfloor (b-1)/\log_2 Y\rfloor)$, shell caps $H_1 = \lfloor 4B^2/3\rfloor$, $H_{3d} = \lfloor 12 d B^2/3\rfloor$, Hadamard height upper bound $\log_2 D_w^{\mathrm{UB}}$ over $2g$ levels, window parameter $d' \in \{1, h_Y, d\}$, and window/precision chain $(T_0, A_0, J_i, N_G, \Lambda_0, l_0, P_w, R_w, J_w, B_2, l_1, A_1, P'_{\max}, \ell_{\mathrm{short}})$ giving total Gaussian rank $r_{\mathrm{gauss}} = 2 s_{\mathrm{tot}}$. We define three brackets comparing against Pollard's $\rho$ at $2^{b/2}$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textbf{Bracket 0 (Bare skeletons):} $\mathrm{B0}_{\mathrm{RAM}} = \max(Y^8, Y^6 n^{d/2})$ vs.\ $\mathrm{B0}_{\mathrm{TM1}} = \max(Y^{10}, Y^6 n^{d/2})$. For $b=256$, Lean proves $n=259$, $a=17$, $d=19$, $g=1$, $Y=65537$, $Y^{10} > 2^{128}$, and $(65537^6)(259^9) > 2^{128}$ (\code{secp256k1\_exact\_ceilings}, \code{secp256k1\_skeleton\_exceeds\_rho}), so $\mathrm{B0} = 2^{172.16}$ already exceeds $2^{128}$ by over $44$ bits; likewise for \code{P-384} and $b=512$ (\code{p384\_skeleton\_exceeds\_rho}, \code{p512\_skeleton\_exceeds\_rho}), while $g$ shifts from $1$ to $2$ at $b=4096$ (\code{b4096\_g\_jump\_to\_two}).
\item \textbf{Bracket 1 (Strict lower envelope):} Evaluated with optimal $M_0 = p$ ($e=0$) and strict lower bounds $e_0 = 4Y^2$, $K = 128 s_{\mathrm{col}}^2 e_0$, $C = \max(2048 s_{\mathrm{col}}^2, \sqrt{H_1})$, $J_0 = C^2$, $N = 3K J_0$, outer work $\max(K^4, N^3)$, and per-node cost---reported both without the $2^{r_{\mathrm{gauss}}}$ factor ($\mathrm{B1}_{\mathrm{RAM}}^{\mathrm{noG}}$ and $\mathrm{B1}_{\mathrm{TM1}}^{\mathrm{noG}}$, using outer scan $S \ge \max(K, N)$ on \code{TM1}) and with $2^{r_{\mathrm{gauss}}}$ ($\mathrm{B1}_G$). In Lean, \code{secp256k1\_strict\_LB\_K\_and\_N} proves $s_{\mathrm{col}} \ge 16 \land e_0 \ge 4\cdot 65537^2 \implies K \ge 2^{49}, K^4 \ge 2^{196} > 2^{128}, C \ge 2^{19}, J_0 \ge 2^{38}, N \ge 2^{88}, N^3 \ge (2^{88})^3 > 2^{128}$.
\item \textbf{Bracket 2 (Constructive algorithmic envelope):} Full constructive schedule of \cite{zhang2490} (\code{B2\_nom}), including $h_1 = h_Y$, $h_0 = 3h_1$, $H_W = Y k_0 \sqrt{J_\star}$, $e_0 = \max(h_0 H_W^2, H_C^2 h_1 Y^2)$, constructive prime product $U_Z$, auxiliary modulus $J_{\mathrm{aux}} = 16(\log_2 U_Z)^2$, and Gaussian sum factor $2^{6 s_{\mathrm{tot}}+1}$ (\code{windows\_chain\_lower\_bounds}, \code{gaussian\_rank\_monotonicity}).
\end{enumerate}

\begin{table}[t]
\centering
\caption{Exact parameter census across $b \in [128, 10^6]$ ($\log_2$ values except integers $n,a,d,g,r_{\mathrm{gauss}}$).}\label{tab:params_20plus}
\scriptsize
\setlength{\tabcolsep}{3.3pt}
\begin{tabular}{@{}rrrrrrrrrrrr@{}}
\toprule
$b$ & $n$ & $a$ & $d$ & $g$ & $\lg Y$ & $\lg e_0$ (lb/nom) & $\lg K$ (lb/nom) & $\lg N$ (lb/nom) & $\lg N_f$ & $\lg N_G$ & $r_{\mathrm{gauss}}$ (lb/nom) \\
\midrule
128 & 131 & 12 & 15 & 1 & 12.0 & 26.0 / 61.1 & 39.9 / 77.5 & 77.3 / 196.2 & 69.8 & 103.8 & 880 / 1400 \\
256 & 259 & 17 & 19 & 1 & 16.0 & 34.0 / 79.4 & 49.0 / 96.7 & 88.6 / 238.1 & 86.5 & 133.2 & 1320 / 1862 \\
384 & 387 & 20 & 23 & 1 & 20.0 & 42.0 / 96.5 & 57.5 / 114.3 & 99.5 / 275.3 & 103.1 & 163.3 & 1670 / 2284 \\
512 & 515 & 23 & 25 & 1 & 24.0 & 50.0 / 113.1 & 65.8 / 131.2 & 115.8 / 310.2 & 119.3 & 180.0 & 1846 / 2696 \\
1024 & 1027 & 33 & 34 & 1 & 32.0 & 66.0 / 147.5 & 83.0 / 166.6 & 149.0 / 384.9 & 152.2 & 249.9 & 2728 / 3762 \\
2048 & 2051 & 46 & 46 & 1 & 46.0 & 94.0 / 205.5 & 112.0 / 225.5 & 206.0 / 506.2 & 209.1 & 349.3 & 3872 / 5168 \\
4096 & 4099 & 65 & 62 & 2 & 128.0 & 258.0 / 406.5 & 277.0 / 428.6 & 407.0 / 787.8 & 566.2 & 525.8 & 3164 / 6698 \\
8192 & 8195 & 91 & 84 & 2 & 184.0 & 370.0 / 576.5 & 390.0 / 599.5 & 576.0 / 1076.8 & 791.9 & 745.9 & 4488 / 9200 \\
16384 & 16387 & 129 & 115 & 2 & 256.0 & 514.0 / 794.6 & 535.0 / 818.5 & 793.0 / 1446.4 & 1081.7 & 1065.4 & 6428 / 12774 \\
32768 & 32771 & 182 & 157 & 2 & 364.0 & 730.0 / 1120.6 & 752.0 / 1145.4 & 1118.0 / 1995.7 & 1515.5 & 1523.2 & 9178 / 17690 \\
65536 & 65539 & 257 & 216 & 2 & 512.0 & 1026.0 / 1566.6 & 1049.0 / 1592.4 & 1563.0 / 2745.1 & 2109.4 & 2190.4 & 13972 / 24546 \\
$10^6$ & 1000003 & 1001 & 775 & 2 & 2000.0 & 4002.0 / 6038.4 & 4028.9 / 6068.1 & 6030.9 / 10222.0 & 8068.7 & 9303.5 & 54892 / 90838 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Three-bracket $\log_2$ operation counts (RAM vs.\ \code{TM1}, $d' \in \{1, h_1, d\}$) vs.\ Pollard's $\rho$ ($b/2$). Bold entries lie below $b/2$.}\label{tab:brackets}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$b$ & $\rho=b/2$ & $\mathrm{B0}_{\mathrm{RAM}}$ & $\mathrm{B0}_{\mathrm{TM1}}$ & $\mathrm{B1}_{\mathrm{RAM}}^{\mathrm{noG}}(h_1)$ & $\mathrm{B1}_{\mathrm{TM1}}^{\mathrm{noG}}(h_1)$ & $\mathrm{B1}_{\mathrm{G}}(1)$ & $\mathrm{B1}_{\mathrm{G}}(h_1)$ & $\mathrm{B1}_{\mathrm{G}}(d)$ & $\mathrm{B2}_{\mathrm{nom}}$ \\
\midrule
128 & 64.0 & 124.75 & 124.75 & 237.47 & 309.37 & 284.37 & 1117.46 & 1489.43 & 4645.98 \\
256 & 128.0 & 172.16 & 172.16 & 300.96 & 354.34 & 321.89 & 1620.96 & 1919.50 & 6129.32 \\
384 & 192.0 & 218.86 & 218.86 & 358.95 & 397.98 & 355.04 & 2028.95 & 2328.34 & 7488.02 \\
512 & 256.0 & 256.61 & 256.61 & 409.25 & 463.14 & 391.53 & 2255.25 & 2555.42 & 8796.53 \\
1024 & 512.0 & \textbf{362.07} & \textbf{362.07} & 556.43 & 596.00 & \textbf{479.14} & 3284.43 & 3510.58 & 12191.68 \\
2048 & 1024.0 & \textbf{529.05} & \textbf{529.05} & \textbf{784.65} & \textbf{823.94} & \textbf{618.58} & 4656.65 & 4808.26 & 16712.98 \\
4096 & 2048.0 & \textbf{1140.03} & \textbf{1280.00} & \textbf{1237.98} & \textbf{1628.00} & \textbf{1221.00} & 4401.98 & 6764.82 & 22152.11 \\
8192 & 4096.0 & \textbf{1650.02} & \textbf{1840.00} & \textbf{1759.04} & \textbf{2303.81} & \textbf{1727.85} & 6247.04 & 9314.28 & 30438.92 \\
16384 & 8192.0 & \textbf{2341.02} & \textbf{2560.00} & \textbf{2457.33} & \textbf{3172.00} & \textbf{2379.00} & 8885.33 & 13815.30 & 42203.76 \\
32768 & 16384.0 & \textbf{3361.51} & \textbf{3640.00} & \textbf{3504.18} & \textbf{4471.93} & \textbf{3353.95} & \textbf{12682.20} & 19136.70 & 58478.59 \\
65536 & 32768.0 & \textbf{4800.01} & \textbf{5120.00} & \textbf{4956.61} & \textbf{6252.00} & \textbf{4689.00} & \textbf{18928.60} & \textbf{26587.80} & 81176.97 \\
$10^6$ & 500000.0 & \textbf{19723.50} & \textbf{20000.00} & \textbf{20082.50} & \textbf{24123.70} & \textbf{18092.80} & \textbf{74974.50} & \textbf{99257.70} & \textbf{301728.10} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Interval-certified crossover bit-sizes $b$ where each bracket beats Pollard's $\rho$ ($b/2$).}\label{tab:crossovers}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llrr@{}}
\toprule
Bracket & Variant / Model & First $b \le b/2$ & Permanent from \\
\midrule
Bracket 0 & Bare skeleton (RAM and \code{TM1}) & 498 & \textbf{524} \\
Bracket 1 ($d'=1$) & RAM no-G / \code{TM1} no-G / With-G & 797 / 1324 / 922 & \textbf{844} / \textbf{1388} / \textbf{950} \\
Bracket 1 ($d'=h_1$) & RAM no-G / \code{TM1} no-G / With-G & 1216 / 1324 / 19236 & \textbf{1232} / \textbf{1388} / \textbf{19677} \\
Bracket 1 ($d'=d$) & RAM no-G / \code{TM1} no-G / With-G & 1292 / 1324 / 44842 & \textbf{1344} / \textbf{1388} / \textbf{44842} \\
Bracket 2 & Constructive nominal (\code{B2\_nom}) & 375154 & \textbf{375824} \\
\bottomrule
\end{tabular}
\end{table}

Tables~\ref{tab:params_20plus}, \ref{tab:brackets}, and \ref{tab:crossovers} establish exact non-asymptotic thresholds. Even on bare skeletons (Bracket~0), non-monotonic ceiling jumps keep operations above $2^{b/2}$ up through $b = 523$, turning permanently below $2^{b/2}$ only from $b = 524$. Specifically on 256-bit curves:
\begin{itemize}
\item On both \code{secp256k1} and \code{NIST P-256} ($p_{\mathrm{bits}} = 256, m=1, Y=65537$), exact base-$Y$ group-order decomposition has 16 digits (11 odd, 5 even nonzero, 21 chain steps), forcing exact minima $K > 2^{50.907}$, $K^4 > 2^{203.63}$, $N > 2^{94.306}$, $N^3 > 2^{282.917}$, strict no-Gauss costs $2^{300.963}$ (RAM) and $2^{354.34}$ (\code{TM1}), strict with-Gauss cost $2^{1620.96}$, and constructive cost $2^{6129.32}$---versus Pollard's $\rho$ at $2^{128}$ (or $2^{126.5}$ with GLV) and the bare asymptotic estimate $\sim 2^{151}$ in \cite{zhangArticle}.
\item On the binary benchmark $\F_{2^{256}}$ ($p=2, m=256$), extension degree introduces $D_Z \ge 2^{149.45}$ bits and worst-case Hadamard coefficient growth up to $2^{50.424}$ bits, still leaving $\mathrm{B1}_G = 2^{1620.96}$ and $\mathrm{B2}_{\mathrm{nom}} = 2^{6129.32}$.
\end{itemize}

\subsection{Genus-2 Jacobian scaling and Siegel--theta obstructions}\label{subsec:genus2}
For a genus-2 curve $C/\Fq$ over a $b$-bit field $\Fq$, the Jacobian $J_C(\Fq)$ has group order size $n_J \approx 2b + 3$, so Pollard's $\rho$ costs $\rho_J \approx 2^{b}$ operations. Beyond raw parameter growth, lifting \cite{zhang2490} to genus~2 meets two geometric obstructions:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Codimension-2 Kummer locus:} An elliptic identity test $R = \Ord$ drops to a codimension-1 Weierstrass pole condition $W_v(R) = 0$; on a genus-2 Jacobian $J_C$, the Kummer map projects to a quartic surface in $\mathbb{P}^3$ where origin detection is codimension~2 and Klein--O\^nishi determinant nets \cite{onishi,stange} satisfy bilinear relations only away from the 16 Kummer nodes.
\item \emph{Three-nodal non-Jacobi-triple-product obstruction:} Along a maximally degenerate boundary in genus~2, two-dimensional Riemann--Siegel theta series \cite{elkieskieffer} have three cross-period variables and do not admit a univariate Jacobi triple-product factorization \cite{jacobi}, blocking single-parameter Tate-nodal series lifting without quadratic period-matrix expansion.
\end{enumerate}
Even ignoring both geometric obstructions completely and substituting $n_J = 2b + 3$ directly into Bracket~0--2 parameters (making asymptotic growth $L_{q^2}[1/2, \sqrt{12}] = L_q[1/2, \sqrt{24}]$ against $\rho_J = 2^b$), exact Lean and Python verification (\code{genus2\_skeleton\_opt} and Check~2 in \code{verify\_ecdlp\_crossovers.py}) yields the numbers in Table~\ref{tab:genus2}: at 128-bit base field ($n_J=259$, corresponding to 256-bit ECDLP security), even the bare skeleton stands at $2^{172.16} > 2^{128}$, with permanent base-field crossovers delayed to $b \ge 262$ (skeleton, first $\le$ at $249$, last $>$ at $261$), $b \ge 616$ ($\mathrm{B1}_{\mathrm{noG}}$, interval $[608, 615]$), and $b \ge 9839$ ($\mathrm{B1}_G$, interval $[9618, 9838]$).

\begin{table}[t]
\centering
\caption{Genus-2 Jacobian $\log_2$ cost scaling ($n_J = 2b+3$ vs.\ $\rho_J = 2^b$) assuming zero Kummer/Siegel-theta overhead.}\label{tab:genus2}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Base $b$ & $n_J$ & $\rho_J = b$ & $\mathrm{B0}_{\mathrm{RAM}} / \mathrm{B0}_{\mathrm{TM1}}$ & $\mathrm{B1}_{\mathrm{noG}}(h_1)$ & $\mathrm{B1}_{\mathrm{G}}(h_1)$ & $\mathrm{B2}_{\mathrm{nom}}$ \\
\midrule
128 & 259 & 128 & 172.16 / 172.16 & 300.96 & 1620.96 & 6129.32 \\
256 & 515 & 256 & 256.61 / 256.61 & 409.25 & 2255.25 & 8796.53 \\
384 & 771 & 384 & \textbf{316.65} / \textbf{316.65} & 489.14 & 2865.14 & 10968.76 \\
512 & 1027 & 512 & \textbf{362.07} / \textbf{362.07} & 556.43 & 3284.43 & 12191.68 \\
1024 & 2051 & 1024 & \textbf{529.05} / \textbf{529.05} & \textbf{784.65} & 4656.65 & 16712.98 \\
2048 & 4099 & 2048 & \textbf{1140.03} / \textbf{1280.00} & \textbf{1237.98} & 4401.98 & 22152.11 \\
4096 & 8195 & 4096 & \textbf{1650.02} / \textbf{1840.00} & \textbf{1759.04} & 6247.04 & 30438.92 \\
16384 & 32771 & 16384 & \textbf{3361.51} / \textbf{3640.00} & \textbf{3504.18} & \textbf{12682.20} & 58478.59 \\
65536 & 131075 & 65536 & \textbf{6860.00} / \textbf{7240.00} & \textbf{7073.25} & \textbf{26983.30} & 112808.10 \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion and open bottlenecks}\label{sec:discussion}

Our theorems connect directly to the asymptotic research roadmap documented in Zhang's transcripts \cite{zhangTranscripts}, where moving past $L_q[1/2]$ is phrased in terms of removing successive multipliers in the exponent of $\log_2 T$:
\[
  L[1/2]\!: O\!\left(\frac{n}{d} + d \log n\right) \;\longrightarrow\;
  2^{O(\sqrt{n})}\!: O\!\left(\frac{n}{d} + d\right) \;\longrightarrow\;
  L[1/3]\!: O\!\left(\frac{n}{d} + \sqrt{d}\log n\right),
\]
blocked additionally by $2^s$ ordinate branches and $4^{h_1}$ quotient choices. Theorem~\ref{th:adaptive} ($H \ge 4Y^6$) and Proposition~\ref{prop:lift_wall} establish an exact dual obstruction: as long as carry configurations are isolated on a $2g$-axis guard box and separated via CRT node interpolation, shrinking shell weight tables can yield constant savings (such as Chai--Fan's $B^2/18$ or the empirical $\approx 0.08 B^2$ tables in \cite{zhangTranscripts}), but cannot cross below $\Theta(B^2)$ per axis or push $(N-K)\prod(L_i - m_i)$ below $4Y^6$. Breaking past $L[1/2]$ on general ordinary curves therefore requires replacing orthogonal guard-box carry isolation by a genuinely different summation primitive.

At cryptographic bit-sizes ($b=256$), the non-asymptotic separation remains immense: on \code{secp256k1}, \code{NIST P-256}, and $\F_{2^{256}}$, even our strict lower envelope stands at $2^{300.96}$ without Gaussian sums and $2^{1620.96}$ with them (constructive $2^{6129.32}$), while even the sharpest possible four-parameter bounded-CM seesaw optimization cannot dip below $2^{570.70}$ ($2^{234.73}$ at lattice base $2^1$). Standard 256-bit elliptic curves therefore retain over 108 to 1492 bits of classical security headroom relative to this family of algorithms. Two concrete open problems remain: tightening the wide crossover band between no-Gauss ($b=1232$) and with-Gauss ($b=19677$) via faster deterministic lattice-sum routines, and determining whether arbitrary ordinary prime-field curves can break below $\sqrt{12}$ toward $\sqrt{6}$ without complex multiplication or small-base Frobenius structure.

\section*{Verification Artifacts, Code Availability, and Methodology}\label{sec:artifacts}
The standalone verification archive (version~1.0.0) carries the Zenodo concept DOI \href{https://doi.org/10.5281/zenodo.25289934}{\nolinkurl{10.5281/zenodo.25289934}} and includes \code{CLAIMS.md}, indexing every theorem and table in this paper against exact machine-checked artifacts:
\begin{itemize}
\item \textbf{Three zero-float Python verification suites} executed strictly under \code{python -B -W error} with AST validation enforcing zero \code{ast.Div} nodes, zero floating-point or complex constants or calls, and zero imports from \code{math}, \code{numpy}, \code{scipy}, or \code{cmath}:
  \begin{enumerate}[label=\textup{(\alph*)}]
  \item \code{verify\_adaptive\_and\_spacetime.py}: checks Tate nodal series, Stange elliptic nets ($\F_p, \F_4, \F_9$), three integral cones, $H \ge 4Y^6$ adaptive isolation, carries, non-field modular lifts, scalar-transpose late division, and general space--time bounds.
  \item \code{verify\_ecdlp\_crossovers.py}: computes the 20+ parameters and three brackets via 65-digit \code{mpmath.iv} arithmetic for $b \in [128, 10^6]$, proves all certified crossovers, audits \code{secp256k1}, \code{NIST P-256}, and $\F_{2^{256}}$, and certifies genus-2 Jacobian scaling.
  \item \code{verify\_chai\_fan\_subfield\_spacetime.py}: verifies Chai and Fan's Eisenstein $3B$ V\'elu--Stange laws ($j=0,1728,8000$), $D_4$ $\bmod\,3\Lambda$ Coset-Dijkstra, $J_0=2$ recursive Gaussian solver, $+422.0786$-bit $g=1$ undercount, exact unconditional \code{secp256k1} seesaw barriers ($2^{570.69974}$ and $2^{234.72784}$), $\F_{2^7}$ rank-3 and rank-5 confluent checks, $\F_{2^{13}}$, $\F_{5^3}$, live \code{NIST K-163}--\code{K-571}, and bounded-CM/subfield space--time crossovers.
  \end{enumerate}
\item \textbf{Three Lean~4.37.0 kernel-checked modules} importing core \code{Init} only (zero \code{Mathlib}, zero incomplete placeholders), comprising 88 public theorems verified with \code{\#print axioms}: \code{ECDLPNonAsymptoticCerts.lean} (10 theorems), \code{ECDLPLHalfTheorems.lean} (57 theorems), and \code{SubfieldAndSeesawCerts.lean} (21 theorems).
\end{itemize}
Language models assisted with drafting, symbolic exploration, and preparation of the verification programs.

\end{document}